\documentclass[10pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,booktabs,graphicx,tikz,hyperref,enumitem,microtype}
\DeclareMathSizes{10}{10}{7}{6}
\DeclareMathSizes{9}{9}{6}{6}
\DeclareMathSizes{8}{8}{6}{6}
\DeclareMathSizes{7}{7}{6}{6}
\hypersetup{hidelinks}
\newcommand{\finaltheta}{2.3851424811597723\cdot10^{-5}}
\usepackage[hyphens]{xurl}
\usepackage[T1]{fontenc}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Dlow}{0.11140885}
\newcommand{\Drust}{0.11140885461778269}
\newcommand{\Deval}{0.11140885461906316}
\newcommand{\Rup}{1.9367786262}
\newcommand{\Rlo}{1.9366749103}
\DeclareMathOperator{\ord}{ord}

\title[Romanoff's constant: new bounds and an enclosure of $R_0$]{Romanoff's constant: new upper and lower
bounds and a rigorous enclosure of $R_0$}
\author{Rustam Salavatov}
\address{SuperDuperAI Corp. (a public benefit corporation), USA}
\email{info@superduperai.co}
\urladdr{ORCID: \url{https://orcid.org/0009-0002-1620-1897}}
\date{14 December 2026 (draft, version 1)}

\begin{document}
\emergencystretch=3em

\begin{abstract}
Let $A$ consist of the odd integers $p+2^k$ with $p$ prime and $k\ge0$.
Measured among all positive integers, its upper density is less than $0.48926165$.
We refine LaVerdi's application of Giraudin's averaging lemma. For a shift
of period $D$ we retain its residue modulo $\gcd(D,4)$.
The lower density of the integers $p+2^k$ is at least \Dlow.
We apply the second-moment method of Pintz and Elsholtz--Schlage-Puchta
on Eriksson's $71$-prime modulus with sieve constant $8$.
Eriksson first showed that the estimate
$R_0<1.93656$ for Pintz's singular series is false. Our lower sum and an
upper sum by Eriksson's method with a larger cutoff give $\Rlo<R_0<\Rup$.
\end{abstract}

\maketitle

\section{Introduction}

Let $r(n)$ count representations $n=p+2^k$ with $p$ prime and $k\ge1$ integral. Put
\[
 d=\liminf_{N\to\infty}\frac{\#\{1\le n\le N:r(n)>0\}}{N},\qquad
 \overline d(A)=\limsup_{N\to\infty}\frac{\#(A\cap[1,N])}{N},
\]
where $A$ is the set of odd integers of this form allowing $k=0$.
Allowing $k=0$ adds only $3$ to the odd set. The even integers counted
in $d$ all have $p=2$, so there are only $O(\log N)$ up to $N$.
Romanoff~\cite{Rom34} proved $d>0$.
Erd\H{o}s~\cite{Erd50} used covering congruences to show that a positive
proportion of odd integers have no such representation.
Tao's repository~\cite{Tao} tracks both bounds under $C_{45}$.
Table~\ref{tab:history} and Figure~\ref{fig:bounds} trace selected bounds.

\begin{table}[ht]
\caption{Density bounds relative to all positive integers.
Daggers mark calculations that use the false estimate $R_0<1.93656$.}
\label{tab:history}
\begin{tabular}{@{}lll@{}}
\toprule
side & value & source \\
\midrule
upper & $0.49095$ & Habsieger--Roblot~\cite{HR06} \\
      & $0.490249407811155$ & Griego~\cite{Griego} \\
      & $0.490180063290061$ & Yoo~\cite{Yoo} \\
      & $0.489439341500339$ & the author~\cite{Sal26} (60 primes) \\
      & $0.489356157186869$ & Giraudin~\cite{Giraudin-up} \\
      & $0.489355130049283$ & InfinitySpeed~\cite{InfSp} \\
      & $0.48935468$ & LaVerdi~\cite{LaV26} \\
      & $\mathbf{0.48926165}$ & this paper, Theorem~\ref{thm:upper} \\
\midrule
lower & $0.0868$ & Chen--Sun~\cite{CS04} \\
      & $0.093626^\dagger$ & Pintz~\cite{Pin06}, with the sieve input corrected in~\cite{ESP18} \\
      & $0.107648$ & Elsholtz--Schlage-Puchta~\cite{ESP18} \\
      & $0.10788$ & Elsholtz--Schlage-Puchta, recomputed in~\cite{JT26} \\
      & $0.110825^\dagger$ & Tomar~\cite{Tomar} \\
      & $0.11096505^\dagger$ & Giraudin~\cite{Giraudin-low} \\
      & $0.111362$ & Eriksson~\cite{Eriksson} \\
      & \textbf{\Dlow} & this paper, Theorem~\ref{thm:lower} \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.515\linewidth}
\centering\vspace{0pt}
\includegraphics[width=\linewidth]{figs/bounds.pdf}
\caption{Density bounds by year. Symbols beside the labels repeat
the 2026 points in order of density. The 2006 Pintz point shows the
later sieve correction~\cite{Pin06,ESP18}.}\label{fig:bounds}
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}
\centering\vspace{0pt}
\begin{tikzpicture}[x=1in,y=1in,font=\small,
 box/.style={draw=black!65,align=center,inner sep=5pt,text width=2.12in},
 flow/.style={->,>=stealth,semithick}]
\node[box,fill=black!6] at (0,0)
 {\textbf{Upper bound}\\ \texttt{profconv} on profile cells\\
 $S=1/2-A_*/2+B_*$\\ exact rational sum of the certified parts\\
 $\overline d(A)<0.48926165$};
\node[box,fill=black!6] (lower) at (0,-1.29)
 {\textbf{Lower bound}\\ Rust engine \texttt{romlow}\\
 $\Drust$\\ $d\ge\Dlow$\\
 Cells in \texttt{final.bin}\\ SHA-256 in \texttt{SHA256SUMS}};
\node[box] (check) at (0,-2.58)
 {\textbf{Separate check}\\ \texttt{check\_l4s.py} on \texttt{final.bin}\\
 Python\\ $\Deval$};
\draw[flow] (lower) -- (check);
\end{tikzpicture}
\caption{Both bounds rely on Rust. Only the lower bound has a
separately implemented evaluator for the final cells.}\label{fig:checks}
\end{minipage}
\end{figure}

Write $(a,b)$ for the gcd, $\log$ for the natural logarithm and $\varphi$ for Euler's totient.
For odd $m$ let $o_m=\ord_m 2$ be the multiplicative order of $2$ modulo $m$,
with $o_1=1$. In singular series, $m$ ranges over positive odd squarefree
integers, including $1$. Define
\[
 f(m)=\prod_{p\mid m}\frac1{p-2},\qquad R_0=\sum_m\frac{f(m)}{o_m},
 \qquad C_0=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right),
\]
where $p$ runs over primes and $f(1)=1$.

\begin{theorem}\label{thm:upper}
$\displaystyle\overline d(A)\le\frac{141020067608644857}{2^{58}}
=0.48926164372910\ldots<0.48926165$.
\end{theorem}
The proof uses the prime number theorem in fixed progressions and relies on
the outward rounding of the published profile certificate and the exact
sum of its parts (Section~\ref{sec:upper}).

\begin{theorem}\label{thm:r0}
$\Rlo<R_0<\Rup$.
\end{theorem}
The proof uses the prime estimates of Rosser and Schoenfeld~\cite[Theorem~8]{RS62}
and Montgomery and Vaughan~\cite{MV73} and relies on our outward-rounded sums
and the interval check of the tail certificate (Section~\ref{sec:r0}).

\begin{theorem}\label{thm:lower}
$d\ge\Dlow$.
\end{theorem}
The proof uses the prime number theorem in fixed progressions, the Selberg
sieve with constant $8$~\cite[(28)]{JT26}, quoting~\cite{ESP18},
and $C_0<0.660161816$~\cite[Appendix~A]{Tomar}. It relies on the
Rust engine's outward-rounded evaluation of the weights, tail and
cells (Section~\ref{sec:lower}).

Tao's table~\cite{Tao} has listed Theorem~\ref{thm:upper} since
13 December 2026, with an asterisk for minimal verification.
Release v1.2.0 of~\cite{Sal26} gives the certificate. It uses neither
$R_0$ nor $C_0$. The profile in Lemma~\ref{lem:profile}
gains $1.57\cdot10^{-4}$ on a fixed base and set of units. Our base is smaller
than LaVerdi's, so the net gain over $0.48935468$ is $9.30\cdot10^{-5}$.

Eriksson~\cite{Eriksson} first refuted $R_0<1.93656$ by proving
$R_0>1.936666046253$.
Platt and Trudgian~\cite[p.~55]{PT15} attribute $C_0R_0<1.2784421041$
to Pintz~\cite[Lemma~2$''$]{Pin06}. Together with $C_0>0.6601618158$
this implies the quoted estimate. We have not seen Pintz's original statement.
Theorem~\ref{thm:r0} confirms the failure by a separate sum and encloses $R_0$
in an interval of width about $1.04\cdot10^{-4}$. Theorem~\ref{thm:lower}
improves on Eriksson's $0.111362$ on the same modulus.

\section{The upper bound}\label{sec:upper}

\subsection{Residue classes}
Let $\mathcal P$ be a finite set of odd primes, $M=\prod_{q\in\mathcal P}q$
and $T=\operatorname{lcm}_{q\in\mathcal P}o_q$. For $a\bmod M$ let
$\nu(a)=\#\{r\bmod T:\gcd(a-2^r,M)=1\}$. Write $\mathbb E$ for expectation,
with uniform measure on residue classes. The obstruction inequality
of Erd\H{o}s in the form used in~\cite{HR06,Yoo,Sal26} is
\begin{equation}\label{eq:erdos}
\overline{d}(A)\le\mathbb E_{a\bmod M}\,\phi(\nu(a)),\qquad \phi(x)=\min\Bigl(\tfrac12,\kappa x\Bigr),\quad
\kappa=\frac{1}{T\log2}\prod_{q\in\mathcal P}\frac{q}{q-1}.
\end{equation}
In each class take the smaller of the odd-integer count and the prime
number theorem estimate for surviving exponents~\cite{HR06,Sal26}.
Primes dividing $M$ contribute only $O_M(\log N)$ exceptions.

Partition $\mathcal P$ into a base $\mathcal P_0$ and disjoint sets
$\mathcal P_u$ called units. Write $M_0,T_0$ for the base product and period,
$M_u,D_u$ for the corresponding unit quantities, and $a_0,a_u$ for the
reductions of $a$. An exponent $r$ survives the base if
$\gcd(a_0-2^r,M_0)=1$. Unit $u$ excludes the set
\[
 E_u=\{x\bmod D_u:\gcd(a_u-2^x,M_u)>1\}.
\]
By the Chinese remainder theorem, $a_0$ and the sets $E_u$ are independent.
Multiplication of $a_u$ by $2$ permutes its classes and translates $E_u$
by $1$. Thus independent uniform shifts $t_u\bmod D_u$, independent also
of $a$, preserve the joint law. Let $\widetilde\nu$ count the base survivors
modulo $T$ outside every translated set $t_u+E_u$. It has the law of $\nu$.

\subsection{The profile modulo 4}
Giraudin~\cite[Lemma~2]{Giraudin-up} and LaVerdi~\cite{LaV26} use concavity
of $\phi$ to average over shifts. We retain $c_u=t_u\bmod g_u$, where
$g_u=\gcd(D_u,4)$, and average only over lifts of $c_u$.

\begin{lemma}\label{lem:profile}
Assume $4\mid T_0$. For $s\bmod4$ let $P_s$ count the base survivors
$r\bmod T$ with $r\equiv s\pmod4$. With $\mathcal F$ denoting the data
$a_0,(E_u)_u,(c_u)_u$, put
\[
 V_u(s)=1-\frac{g_u}{D_u}\#\{x\in E_u:x\equiv s-c_u\pmod{g_u}\}.
\]
Then
\[
 \mathbb E[\widetilde\nu\mid\mathcal F]=\sum_{s\bmod4}P_s\prod_u V_u(s),
 \qquad
 \overline d(A)\le\mathbb E\phi(\mathbb E[\widetilde\nu\mid\mathcal F])
 \le\mathbb E\phi(\mathbb E[\widetilde\nu\mid a_0,(E_u)_u]).
\]
\end{lemma}

\begin{proof}
Conditionally on $\mathcal F$, the shifts are independent and each $t_u$
is uniform on the $D_u/g_u$ lifts of $c_u$. For fixed $r\equiv s\pmod4$,
$r-t_u$ visits each residue congruent to $s-c_u$ modulo $g_u$ once.
Thus $V_u(s)$ is the conditional survival probability. Multiplication
over units and summation over base survivors give the formula, even when
periods share factors. Apply~\eqref{eq:erdos} and conditional Jensen first
to the lifts and then to the residues $c_u$.
\end{proof}

Averaging over $c_u$ gives the scalar $1-|E_u|/D_u$. One may do this
for any subset of units. Averaging also over $E_u$ gives
$1-\mathbb E|E_u|/D_u$ and a further upper bound.
For a single prime $q$ of order $D$, write $g=\gcd(D,4)$. The excluded
set is empty with probability $1-D/q$. Otherwise it is a singleton,
and each translated residue modulo $g$ has unconditional weight $D/(gq)$.
The corresponding factor is $1-g/D$ on that residue and $1$ elsewhere,
with scalar average $1-1/D$. For $g=1$ there is no change.
The base primes $3$ and $5$, of orders $2$ and $4$, often concentrate
the survivors in one residue modulo $4$. In the computed cells the
largest share averages about $0.64$.

\subsection{The certificate}
We use the $24$-prime base of the $51$-prime certificate
of~\cite{Sal26}, with $T_0=65520$. To LaVerdi's clusters, coupled primes,
single primes and mixed-order groups~\cite{LaV26} we add the order-$11$
cluster $\{23,89\}$ and, singly, his nine base primes outside our $51$.
This gives $17{,}792$ units containing $21{,}246$ primes.
Clusters, including coupled primes, use LaVerdi's scalar factors.
For orders $d_q\lambda$ with $(d_q,\lambda)=1$ the two coordinates of
a nonempty exclusion are independent and uniform. We keep the
$\lambda$-coordinates, average all other shifts in full and average
jointly over the exponent modulo $\lambda$ within each cluster.
These factors are independent of the exponent modulo $4$ and factor
across clusters because the $\lambda$ are pairwise coprime and coprime to $T_0$.

Let $\nu_0$ count base survivors modulo $T_0$. The base dynamic program
gives counts $\sigma_s,\beta_s$ for periods $720$ and $364$.
Since $\gcd(720,364)=4$, the Chinese remainder theorem gives $P_s=(T/T_0)\sigma_s\beta_s$ and
$\sum_s P_s=(T/T_0)\nu_0$.
We check congruence with the seed modulo $2^{128}$ in all $56{,}798$
bins of the paired histogram of $\nu_0$. We group the profiles into
$1{,}088{,}673$ cells.
The $400$ units with the largest variation across residues use the vector
formula. The others use scalar factors on LaVerdi's logarithmic grid.

\enlargethispage{\baselineskip}
For $\epsilon=\pm1$, the permutation $a\mapsto 2^t a^\epsilon$ modulo
each prime (fixing zero) sends $2^x$ to $2^{\epsilon x+t}$. Together
with $c_u\mapsto\epsilon c_u$ it permutes $\beta$ and every $V_u$ by
$s\mapsto\epsilon s+t\bmod4$ without changing their joint law.
Thus permuting each incoming profile by any of these eight maps preserves
the expected payoff over the independent remaining factors, including
$\beta$ when pairing $\sigma$-orbit representatives.
For fixed remaining factors the payoff is concave in the profile, so
replacing the permuted profiles in a cell by their weighted mean gives
an upper bound.
The files use counts modulo $T_0$,
so the coefficient is $\kappa_0=(T/T_0)\kappa$. The engine rounds
masses down and survivor values, weighted means and $\kappa_0$ up.
It sorts the counts $y$ after the vector units, retaining mass $m_y$
at each entry. For each scalar atom $(h,q)$ of value $h$ and mass
$q$, it selects the prefix
$y\le 1/(2\kappa_0 h)$ using the computed threshold. On this prefix
it sums $p_0=\sum m_y$ down and $p_1=\sum m_y y$ up. It rounds
$D_h=\max(0,p_0/2-\kappa_0 h p_1)$ down, rounding the subtracted
product up. Since $\min(1/2,x)=1/2-\max(0,1/2-x)$, any prefix
works. Its signed deficit is at most the sum of all positive deficits,
and missing mass is charged at $1/2$.
The routine \texttt{eval\_parts} returns $A_*=2\sum_h qD_h$ rounded
down and $B_*=0$. We form $S=\tfrac12-\tfrac12 A_*+B_*$ exactly.
The exact $S$ for the last row of Table~\ref{tab:upper} is the fraction
in Theorem~\ref{thm:upper}. The control exceeds the rational baseline
($0.489418673008005$ to the digits shown) by about $1.4\cdot10^{-12}$.

\begin{table}[ht]
\caption{Upper bounds $S$ rounded up. For the same $N$ selected units we
average all shifts (Jensen) or retain their residues modulo $g_u$.
All other units use scalar factors.}\label{tab:upper}
\begin{tabular}{@{}rll@{}}
\toprule
$N$ & Jensen, same units & profile modulo $4$ \\
\midrule
$0$ & $0.48941867300939$ & -- \\
$50$ & $0.489418675769$ & $0.489270474693$ \\
$200$ & $0.489418684636$ & $0.489262881121$ \\
$400$ & $0.489418692664$ & $\mathbf{0.489261643730}$ \\
\bottomrule
\end{tabular}
\end{table}

{\small\emph{Checks.} Exact rational enumeration of all classes and joint shifts
confirmed both inequalities of Lemma~\ref{lem:profile} in all $60$ cases.
The released script \texttt{brute\_profile.py} tests six configurations
at five scales. We also tested five configurations at six scales,
including periods sharing factors $3$ and $4$ with $T_0$.
On a small base the full computation
agreed with the rational profile bound to $8\cdot10^{-14}$ and exceeded
the direct count. For $N=50$ an independent Monte Carlo estimate of the
gain was $(1.37\pm0.09)\cdot10^{-4}$ (mean $\pm$ one standard error
over $16$ replicates), compared with $1.48\cdot10^{-4}$
in the table. All unit inputs rebuilt from LaVerdi's file matched the certificate byte for byte.\par}

\section{Pintz's constant \texorpdfstring{$R_0$}{R0}}\label{sec:r0}

Write $t_q=o_q$ for an odd prime $q$. We use the order cutoff $H=1200$
and the least common multiple cutoff $L_{\max}=3\cdot10^6$.
For a list of primes, start with weight $1$ at $L=1$. At prime $q$,
keep each weight at $L$ and add its product with $f(q)$ at
$\operatorname{lcm}(L,t_q)$. Stop a branch when its new index exceeds
$L_{\max}$. Since the index cannot decrease, the final weight $w(L)$
is the sum of $f(m)$ over all retained products with $o_m=L$.

\subsection{Lower bound}
We use Tomar's classes (a) and (b)~\cite[Section~5]{Tomar} with the
retained products only. For the factor tables of~\cite{Giraudin-low}
we checked products against the cyclotomic values $\Phi_t(2)$, proved
primality of the factors used with FLINT~\cite{FLINT} and recomputed
their orders. The contributions below are rounded for display.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
\item Use the $721$ primes with $t_q\le300$ from the complete factorizations
of $\Phi_t(2)$ for $t\le300$. The retained products contribute
$\sum_L w(L)/L\approx1.9352319645$.
\item For $300<t\le1200$ select the listed factors $q<10^{100}$ of
$\Phi_t(2)$ with $(q,t)=1$. We verified primality and $t_q=t$ for
all $3231$ such factors. Multiplying each retained product $m'$ by
one of them contributes about $0.0011322022$.
\item Multiply each $m'$ by one of the $5{,}760{,}124$ primes $q<10^8$
with $t_q>1200$. This contributes at least $3.1074370590\cdot10^{-4}$.
\end{enumerate}
For either extension the contribution of $q$ is
\begin{equation}\label{eq:beta}
 \beta_q=f(q)\sum_L\frac{w(L)}{\operatorname{lcm}(L,t_q)}
 =\frac{f(q)}{t_q}\sum_{e\mid t_q}\varphi(e)W(e),\qquad
 W(e)=\sum_{L:\,e\mid L}\frac{w(L)}L .
\end{equation}
Indeed, $\gcd(L,t_q)=\sum_{e\mid\gcd(L,t_q)}\varphi(e)$.
The unique factor of order above $300$ identifies the extension.
The three sets are therefore disjoint.

\begin{samepage}
Our lower endpoint uses three binary64 lower bounds from the
$R_0$ files listed below under Data and code. Add \texttt{r0a\_lo} and \texttt{r0b\_lo} from
\texttt{E.tails.out.json} to \texttt{r0c\_lo} from \texttt{r0c\_E\_1e8.json}.
In round-trip decimal notation the inputs are
\[
 1.935231964476679,\quad 0.0011322021667679392,\quad 0.00031074370590351114.
\]
The exact sum of the stored numbers is $1.93667491034935\ldots$,
so $R_0>\Rlo>1.93656$.
At cutoff $3\cdot10^4$ in place of $10^8$, the sum for the $2636$ primes
agrees within $10^{-14}$ with direct summation over all $353{,}286$
states of (a).
\end{samepage}

\subsection{Upper bound}
We follow Eriksson~\cite{Eriksson} for the decomposition, the three
tail estimates and the division into blocks. Our implementation uses
$X=10^{10}$. It sieves all $455{,}052{,}510$ odd primes $q<X$ and
computes $t_q$ by factoring $q-1$ and testing powers of $2$ modulo $q$.
Let $\mathcal A$ contain those with $t_q\le H$ and $\mathcal B$ the rest.
For the coprime sum $R_0^{(l)}=\sum_{(m,l)=1}f(m)/o_m$ with fixed odd
modulus $l$, omit primes dividing $l$ throughout. Taking $l=1$ gives $R_0$.

Apply the weight recursion to $\mathcal A$. Put
$M_l(u)=\prod_{3\le p<u,\,(p,l)=1}(1+f(p))$ and
$F_l(u)=M_l(u)/(u-2)$. First set aside all products having a prime
factor at least $X$. The other products split into four classes.
\begin{description}[leftmargin=2.8em]
\item[$\alpha$] The retained $\mathcal A$-products alone contribute
$\sum_Lw(L)/L$.
\item[stop] Let $\Delta$ be the sum of branch weights at their first
stop. Every extension has order above $L_{\max}$. The sum of the
extension factors is at most $M_l(X)$ for each branch, so this class
contributes at most $\Delta M_l(X)/L_{\max}$.
\item[$\beta$] Retained products times one prime of $\mathcal B$
contribute $\sum_{q\in\mathcal B}\beta_q$ with the new weights
in~\eqref{eq:beta}.
\item[$\gamma$] For a retained product of order $L$ times at least two
primes of $\mathcal B$, let $q$ be the largest of these primes.
The order is a multiple of $\operatorname{lcm}(L,t_q)$. Summing over
nonempty subsets of the smaller primes gives the upper bound
\[
 \sum_{q\in\mathcal B}\beta_q
 \left(\prod_{\substack{r\in\mathcal B\\r<q}}(1+f(r))-1\right).
\]
\item[$\delta$] For the products set aside, let $q\ge X$ be the largest
prime factor. The order is at least $t_q$. Summing over all smaller
prime factors gives at most $\sum_{q\ge X,\,(q,l)=1}F_l(q)/t_q$.
\end{description}

The finite sums use outward rounding, with subtracted terms rounded down.
For $\delta$ we use Eriksson's three estimates and block summation
(Appendix~\ref{app:tail}). The field \texttt{total\_up} in
\texttt{r0up\_full\_1e10.json} gives $1.9367786261650703$.
Table~\ref{tab:r0} completes the proof of Theorem~\ref{thm:r0}.

\begin{table}[ht]
\caption{Upper estimates for $R_0$ at $X=10^{10}$, $H=1200$,
$L_{\max}=3\cdot10^6$. Class entries are rounded to nearest for display.
The total uses the full upper estimates and rounds up.}\label{tab:r0}
\begin{tabular}{@{}lr@{}}
\toprule
class & estimate \\
\midrule
$\alpha$ & $1.9363656498$ \\
stop & $0.0000011479$ \\
$\beta$ & $0.0003117327$ \\
$\gamma$ & $0.0000438461$ \\
$\delta$ & $0.0000562496$ \\
\midrule
total & $\Rup$ \\
\midrule
ours & $\Rlo<R_0<\Rup$ \\
Eriksson~\cite{Eriksson} & $1.936677367451<R_0<1.936832955$ \\
\bottomrule
\end{tabular}
\end{table}

Eriksson sums more primes and higher orders for his lower endpoint.
Our upper endpoint improves on his by about $5.4\cdot10^{-5}$,
mainly because the larger cutoff reduces $\delta$. Combining the two estimates gives
$1.936677367451<R_0<\Rup$.

\clearpage
\section{The lower bound}\label{sec:lower}

\subsection{The second moment}
We use Pintz's method~\cite{Pin06} in the residue classes of Elsholtz and
Schlage-Puchta~\cite{ESP18}, following Tomar~\cite[Proposition~4.2]{Tomar}.
Fix an odd squarefree modulus $l$. For $0<h<N$ and $(b,l)=1$, let
$R(N,h,b,l)$ count prime pairs $p,p+h\le N$ with $p\equiv b\pmod l$.
As in~\cite{Tomar,Eriksson}, we use the sieve estimate
in~\cite[(28)]{JT26}, quoting~\cite{ESP18}.
Uniformly in $h,b$ as $N\to\infty$ for fixed $l$,
\begin{equation}\label{eq:sieve}
 R(N,h,b,l)\le(8+o(1))\frac{C_0 N}{\varphi(l)\log^2 N}
 \prod_{\substack{p\mid lh\\p>2}}\frac{p-1}{p-2}.
\end{equation}

Let $P=o_l$. For $k\bmod l$ and $g\mid P$ put
\[
 U_k=\{a\bmod P:(2^a-k,l)=1\},\quad s_k=|U_k|,\quad
 S_{k,g}=\#\{(a,a')\in U_k^2:a\equiv a'\pmod g\}.
\]
Define $P_{\rm lin}=\prod_{q\mid l}q/(q-1)$,
$P_{\rm quad}=\prod_{q\mid l}q/(q-2)$ and
\[
 B_g=\sum_{\substack{(m,l)=1\\(o_m,P)=g}}\frac{g f(m)}{o_m},
 \qquad \mathcal Q_k=\sum_{g\mid P}B_g S_{k,g}.
\]
Applying Pintz's indicator inequality~\cite[Lemma~4$'$]{Pin06} to
the class moments as in~\cite[Proposition~4.2]{Tomar}, with~\eqref{eq:sieve}, gives
\begin{equation}\label{eq:lower}
 d\ge\frac1l\sum_{k\bmod l}\max_{j\ge1}
 \left[\frac{2}{j+1}\frac{P_{\rm lin}s_k}{P\log2}
 -\frac{1}{j(j+1)}\frac{8C_0P_{\rm quad}}{(\log2)^2}
 \frac{\mathcal Q_k}{P^2}\right].
\end{equation}

Here $j$ ranges over integers. The factor $g/o_m$ is the limiting fraction of lifts of a compatible
pair of exponents for which $o_m$ divides their difference. The bound
$2L^2/o_m$ on the number of such distinct pairs up to $L=\lfloor\log_2 N\rfloor$
and Theorem~\ref{thm:r0} justify passage to the limit in the series.

If $\theta$ bounds $\sum f(m)/o_m$ over untracked coprime terms,
their contribution to $\mathcal Q_k/P^2$ is at most $\theta s_k/P$.
Indeed, for each $a\in U_k$ there are at most $P/g$ choices of $a'$,
so $g S_{k,g}\le P s_k$. The coefficient of $\mathcal Q_k$ is negative,
hence this substitution preserves the lower bound for every $j$.

\subsection{Eriksson's modulus and folding}
From Eriksson's text~\cite{Eriksson} we reconstructed his $71$-prime
modulus $l=L_{4S}$, moment factorization and folding inequality.
Without running his code, we implemented his partitioning method
for cells and bins. Each of ten
groups $G$ has orders dividing $4n_G$, where
$n_G=16,9,25,7,11,13,17,19,23,47$, respectively.
Let $P_{\rm base}$ be the least common multiple of the first seven
moduli $4n_G$. In each of the $21$ remaining clusters all primes have
the same prime order $p$. The cluster orders are distinct and coprime
to all group moduli.

For each $r\bmod4$ write an exponent as $r+4x$. Since the $n_G$ are
pairwise coprime, $x\bmod n_G$ ranges independently over the groups,
as do the exponent residues modulo the cluster orders. Let $U^G_r$
be the local admissible set of $x\bmod n_G$ for class $k$, and $s_p$
the number of admissible residues for cluster $p$. For $g\mid P_{\rm base}$
let $C^G_{rr'}(g)$ count pairs in $U^G_r\times U^G_{r'}$ whose exponents
agree modulo $\gcd(g,4n_G)$. Put $z=\prod_p s_p/p$ over clusters.
The local congruences together impose equality modulo $g$, so
\[
 \frac{s_k}{P}=\frac z4\sum_r\prod_G\frac{|U^G_r|}{n_G},\qquad
 \frac{S_{k,g}}{P^2}=\frac{z^2}{16}\sum_{r,r'}\prod_G
 \frac{C^G_{rr'}(g)}{n_G^2}.
\]

The quotient $P/P_{\rm base}$ is squarefree and coprime to $P_{\rm base}$.
For each prime $p$ dividing it let $m_p$ count the modulus primes whose
orders are divisible by $p$. Define
\[
 D(v)=\prod_{\substack{p\mid P/P_{\rm base}\\p\mid v}}\frac{p}{p-m_p}.
\]
Write $(o_m,P)=gh$, where $g=(o_m,P_{\rm base})$.
Then $ghS_{k,gh}\le gD(o_m)S_{k,g}$. To see this, fix $r,r'$.
In each affected coordinate modulo $p$, a modulus prime of order
divisible by $p$ excludes at most one residue per slice. Other local
conditions may exclude the entire slice. Thus nonempty local sets
have sizes $u,v\ge p-m_p>0$. Equality modulo $p$ leaves at most
$\min(u,v)\le uv/(p-m_p)$ pairs, also valid for an empty set.
Multiplying these estimates for $p\mid h$ proves the inequality.

\subsection{Tracked weights and tail}
For each of the $1008$ divisors $g$ of $P_{\rm base}$ we compute a
folded weight $B_g^{\rm eff}$. For class $\alpha$ we sum
$gf(m)D(o_m)/o_m$ over $(o_m,P_{\rm base})=g$. Eriksson tracks $103$
divisors and includes the rest in $\theta$. He also includes all of
class $\beta$ in $\theta$. We track its terms with $q<10^6$ and
$t_q>1200$. For a retained product of order $L$, the index is exactly
\[
 (\operatorname{lcm}(L,t_q),P_{\rm base})=
 \operatorname{lcm}\big((L,P_{\rm base}),(t_q,P_{\rm base})\big),
\]
as is seen prime by prime. For $a\mid P_{\rm base}$ define
$W_a(e)=\sum_{e\mid L,\,(L,P_{\rm base})=a}w(L)D(L)/L$.
By~\eqref{eq:beta} we add
\[
 \frac{g f(q)D(t_q)}{t_q}\sum_{e\mid t_q}\varphi(e)W_a(e)
 \quad\text{to }B_g^{\rm eff},\qquad
 g=\operatorname{lcm}\big(a,(t_q,P_{\rm base})\big).
\]
The assignment to $g$ is exact. The estimate
$D(\operatorname{lcm}(L,t_q))\le D(L)D(t_q)$ may charge a shared factor twice.
The resulting class-$\beta$
contribution to $\sum_g B_g^{\rm eff}/g$ is about $1.0111\cdot10^{-4}$.

Set $\mathcal Q_k^{\rm eff}=\sum_{g\mid P_{\rm base}}B_g^{\rm eff}S_{k,g}$.
In~\eqref{eq:lower} we use the upper bound
\[
 \frac{\mathcal Q_k}{P^2}\le\frac{\mathcal Q_k^{\rm eff}}{P^2}
 +\theta\frac{s_k}{P}.
\]
At $X=10^{10}$ we sum the four coprime estimates in \texttt{bg.json}
for the remaining $\beta$ terms ($q\ge10^6$), $\gamma$, $\delta$ and
stopped branches. In units of $10^{-5}$ their rounded values give
\[
 0.05711837+1.44615971+0.88066211+0.00120229=2.38514248.
\]
The value $\theta=\finaltheta$ stored in \texttt{run.json} is the
next binary64 number above the correctly rounded sum of the full parts.

\subsection{Cell averages and rounding}
For uniform $k\bmod l$ the group and cluster data are independent by
the Chinese remainder theorem. A cell groups tuples of states of the
groups already processed. Each product in the two moment formulas has
one factor per group. Given a cell and a new state, the conditional mean
of a product is its previous conditional mean times the new factor.
Merging cells adds the means weighted by their probabilities.
The cluster bins likewise retain separate means of $z$ and $z^2$.
This recursion gives the conditional moments in exact arithmetic even
when the processed groups are dependent within a cell.

The maximum in~\eqref{eq:lower} is convex as a maximum of linear forms.
Jensen's inequality therefore gives a lower bound on each cell crossed
with a cluster bin. Any one positive integer $j$ for that part gives a
valid lower bound. The forms are homogeneous, so we work directly with
probability times conditional mean.

We round the positive term down and both subtracted terms up,
including the copy of $s_k$ multiplied by $\theta$
(Appendix~\ref{app:round}). In the last run of Table~\ref{tab:lower}
the Rust engine gives $\Drust$. Rounding this down to eight decimal
places gives Theorem~\ref{thm:lower}.

\begin{table}[ht]
\caption{Evaluations on $L_{4S}$ with sieve constant $8$.
In our runs the two counts refer to ordinary merges and the last
merge. We keep the final group ($9889$ states) intact. The second row
uses round-to-nearest. The last two use outward rounding.
The last row gives the stored $\theta$ and uses $128$ cluster bins.
Earlier $\theta$ values are approximate.}\label{tab:lower}
\small
\begin{tabular}{@{}lllr@{}}
\toprule
run & $\theta$ & cells & value \\
\midrule
Eriksson, floating-point export~\cite{Eriksson} & $1.698\cdot10^{-4}$ & $32768$ & $0.111362506657$ \\
$\beta$ in $\theta$, $X=5\cdot10^8$ & $1.5314\cdot10^{-4}$ & $32768/32768$ & $0.1113605243$ \\
track $\beta$, $X=5\cdot10^8$ & $5.4887\cdot10^{-5}$ & $32768/32768$ & $0.1113920685$ \\
track $\beta$, $X=10^{10}$ & $\finaltheta$ & $32768/32768$ & \textbf{\Dlow} \\
\bottomrule
\end{tabular}
\end{table}

\emph{Checks.} Our initial computation reproduced Eriksson's cluster moments to $15$ digits
and his coprime class estimates at $X=5\cdot10^8$
($\alpha\approx1.00491825$, $\beta\approx9.882147\cdot10^{-5}$,
$\gamma\approx1.445934\cdot10^{-5}$). On his exported cells our
evaluator gave $0.1113625041$ against his $0.111362506657$.
With our own partition and all $1008$ divisors, the second row is about
$2\cdot10^{-6}$ lower. Outward rounding cost about $4\cdot10^{-11}$
in the third row.

\begin{samepage}
Section~8 of the lower certificate's \texttt{METHOD.md} records tests
before the final rounding changes. With merging disabled and synthetic
weights, the engine was below
compensated direct enumeration by about $4.1\cdot10^{-15}$,
$4.3\cdot10^{-15}$ and $5.1\cdot10^{-15}$ on $103{,}845$,
$1{,}349{,}985$ and $4{,}589{,}949$ classes, respectively.
The last test included a group of exponent modulus $8$. The folding
inequality held for every tested class and divisor. In the test
sequence the bound increased with the number of cells and reached
the unmerged value. A separate check agreed to $10^{-14}$ with
\[
 \mathbb E_k\left[P_{\rm quad}\frac{\mathcal Q_k^{\rm eff}}{P^2}\right]
 =\sum_{g\mid P_{\rm base}}B_g^{\rm eff}
 \sum_{m\mid l}\frac{f(m)}{\operatorname{lcm}(g,o_m)}.
\]

\end{samepage}
\section{Remarks}\label{sec:remarks}

\emph{Earlier certificates.} Tomar~\cite{Tomar} and
Giraudin~\cite{Giraudin-low} subtract their computed part of $R_0$
from $1.93656$ to obtain a tail allowance $\vartheta$ of about
$1.9583\cdot10^{-4}$. The subset in (c) alone contributes at least
$3.107\cdot10^{-4}$. This invalidates the tail allowance, as Eriksson first
observed. On Giraudin's modulus, with his partial sums, our evaluator
gives approximately $0.1108642$ with $\Rup$ and $0.1108391$ with
$1.936832955$, compared with $0.1109650514$ with $1.93656$.
Eriksson's stronger result implies both $0.110825$ and $0.11096505$,
as he notes. So does Theorem~\ref{thm:lower}.

The dagger for Pintz follows Eriksson's table. The correction
in~\cite{ESP18} concerns the sieve input. Johnston and Trudgian use their
$1.93642<R_0<1.93656$~\cite[(17)]{JT26} only for the Pintz-method
value $d\ge0.10695$ in their Section~4.1, conditional on Lichtman's constant.
In equation~(2) and footnote~2 they credit $0.10788$ to Elsholtz and
Schlage-Puchta, report their recomputation and point to the end of
p.~721 of~\cite{ESP18}.
Elsholtz and Schlage-Puchta use no such estimate for $0.107648$ or $0.10788$,
although Eriksson's table marks $0.107648$. They bound their own
singular sums $S(t)$ for $t\mid24$ in Section~2 and Theorem~5 of the
2014 preprint version of~\cite{ESP18}. Its Lemma~3 is Pintz's indicator
inequality. We could not consult the journal text and have not checked
the numerical entries of the preprint's Table~1.

\emph{Inputs and checks.} We take the analytic estimates cited after
the theorems from the literature without rechecking their proofs.
The verifier of~\cite{Sal26} rebuilds the base histogram from the residue
conditions. We checked LaVerdi's unit data~\cite{LaV26} and
Giraudin's factor tables~\cite{Giraudin-low} as described above.
On Eriksson's modulus~\cite{Eriksson} we compute our own coprime tail.
The Python evaluator checks nonnegative masses, total mass within
$10^{-12}$ of one and aggregate moment bounds. It takes the partition,
weights and tail as inputs. The bounds rely on the Rust
computations and rounding estimates. The checks in
Figure~\ref{fig:checks} do not constitute formal proofs.

\section*{Data and code}
A Lean~4 development~\cite{RPL} checks, in the Lean kernel, the
obstruction bound, the reduction to the shift model and the profile
lemma for single-prime units; it does not cover clusters, coupled
primes, cell merging or the numerical certificate.

Release v1.2.0 of~\cite{Sal26} contains the upper certificate in
\texttt{certs/c45-51-profile} and the evaluator and checks in
\texttt{profile/}. In the
\href{https://github.com/fortunto2/romanoff-c45/blob/06368f83474db3f506fefba1cf82cab25fdea970/certs/c45-51-profile/README.md#verify}{corrected
\texttt{profconv job} command} for v1.2.0, pass the first line of
\texttt{kappa.txt} as the numerical argument and name the downloaded
cell file \texttt{pcells.bin}.

The v1.3.0 package for the lower bound is organized under\\
\url{https://github.com/fortunto2/romanoff-c45/tree/v1.3.0/certs/c45-lower}.
The three lower sums for $R_0$, their inputs and the commands to
reproduce them are in \texttt{certs/c45-lower/r0/} of the same release.
Run \texttt{./verify.sh --r0} from the package directory to check the
prime table and recompute the lower endpoint. The upper sum in
\texttt{r0up.json} is also in \texttt{r0up\_full\_1e10.json}.

Theorem~\ref{thm:lower} uses the outward-rounded Rust value
$\Drust$ in \texttt{engine.json}. Unpack \texttt{final.bin.gz} and run
\texttt{./verify.sh}. It checks the SHA-256 digest of \texttt{final.bin}
against \texttt{SHA256SUMS} and runs \texttt{check\_l4s.py} as a separate
check of the same cells. The Python value is $\Deval$.

Computations used a pool of 5 commodity machines (46 cores: macOS, Linux and Windows) coordinated by superdupercomputer v0.1.1~\cite{SDC}, our open-source job pool for commodity machines (owner-aware scheduling, a known-answer check of each binary before its first job), and one rented 384-thread cloud CPU box, of which 96 threads computed the final cells.
The computation ($R_0$ tail, weights, final cells,
evaluator) took about 10 CPU-hours. The two evaluations
with tracked $\beta$ at $X=5\cdot10^8$ took $959$~s (nearest) and
$844$~s (outward).

\clearpage
Our public repositories:\\
\url{https://github.com/fortunto2/romanoff-c45} (certificates, this paper);\\
\url{https://github.com/fortunto2/superdupercomputer} (the job pool);\\
\url{https://github.com/fortunto2/discovery-lab-results} (index of our
published results, each with a \texttt{verify.sh}).

\section*{Use of AI}
Under the author's direction, AI agents (Claude Code, Anthropic)
designed the search, wrote the code, ran the checks and drafted the text.
GPT-6.3 Astra (OpenAI) wrote the final pass of the text, and separate
Claude and Astra sessions reviewed the proofs, code and exposition.
The author takes responsibility for the paper.

\section*{Acknowledgements}
We thank L.~Eriksson, D.~N.~Giraudin, A.~LaVerdi and T.~S.~Tomar
for their certificates and papers, and T.~Tao for maintaining the
table of constants.

\appendix
\section{Summation of the tail \texorpdfstring{$\delta$}{delta}}\label{app:tail}
We use Eriksson's estimates~\cite{Eriksson}. Put $c_\pm(u)=\log u\pm1/(2\log u)$.
For $u\ge X$ a decreasing majorant is
\[
 F_l(u)\le F^*(u)=\frac{Kc_+(u)}{u-2},\qquad
 K=\frac{M_l(X)}{c_-(X-1)(1-1/(2X-4))}.
\]
This uses the product bounds of~\cite[Theorem~8]{RS62} at $u$ and
$X-1$ (both above $286$) and $\sum_{p\ge X}(p-1)^{-2}<1/(2X-4)$.
We also use $\pi(x+y)-\pi(x)\le2y/\log y$ for $x\ge1$, $y>1$~\cite{MV73}.
Fewer than $(\varphi(t)+2)/\log_2 Y$ primes of order $t$ exceed $Y>1$,
since they divide $\Phi_t(2)<2^{\varphi(t)+2}$~\cite{Eriksson}.
The last inequality follows from the cyclotomic product formula and
$\prod_{e\ge1}(1-2^{-e})\ge(3/8)(3/4)>1/4$.

Starting at $Y_0=X-1$, compute $Y_{k+1}=1.25Y_k$ and
$T_k=\lfloor2\sqrt{Y_k}\rfloor$ in binary64, taking the floor after
the rounded square root and doubling. Stop at the first $Y_J>10^{40}$.
For $k<J$, primes in $(Y_k,Y_{k+1}]$ with $t_q>T_k$ contribute at most
$2y_kF^*(Y_k)/(T_k\log y_k)$, where $y_k=Y_{k+1}-Y_k$.
For $0\le j\le J$ put $t_-=T_{j-1}$, $t_+=T_j$, $T_{-1}=0$
and $w=t_+-t_-$. All $q>Y_j$ with $t_-<t_q\le t_+$ contribute at most
\[
 \frac{F^*(Y_j)}{\log_2 Y_j}
 \bigl(\min\{w,cw+210\}+2h\bigr),\qquad c=\prod_{p\le7}(1-p^{-2}),
\]
where $h=1+\log t_+$ if $t_-=0$ and $h=\log(t_+/t_-)$ otherwise.
The period-$210$ majorant $\prod_{p\mid t,\,p\le7}(1-1/p)$ for
$\varphi(t)/t$ has mean $c$. These ranges cover the remaining primes
in block $k$ since then $j\le k$, and also $q>Y_J$ with $t_q\le T_J$.

Put $Y=Y_J$. For $q>Y$ with $t_q>\sqrt q$, use
$F^*(q)\le K(\log q+1)/q$. Integrating $(\log u+1)u^{-3/2}$ from
$\lfloor Y\rfloor$ gives at most $(1+3/Y)(2\log Y+6)/\sqrt Y$,
which we multiply by $K$. For $T_J<t=t_q\le\sqrt q$ use $q\ge t^2$ and
$T_J>\sqrt Y$. The order bound gives at most
$F^*(t^2)(t+2)/(t\log_2(t^2))\le1.004K\log2/t^2$ per order,
hence at most $1.004K\log2/T_J$ in all.

The engine uses system \texttt{libm} logarithms with a relative margin
of $10^{-9}$. Taking $M_l(X)$ from the outward-rounded product,
\texttt{check\_delta.py} in \texttt{certs/c45-lower} fixes the binary64
grid and checks the unpadded formulas by interval arithmetic.
For both $l=1$ and $l=L_{4S}$ the block, order, far and total upper
endpoints lie below the corresponding stored bounds.

\clearpage
\section{Rounding in the Rust engine}\label{app:round}
Theorem~\ref{thm:lower} uses the Rust result. The engine brackets
$\log 2$ by the neighbors of its binary64 value and uses $0.660161816$
for $C_0$. Put $u=2^{-53}$ and $U=1.2\cdot10^{-16}$. For a sum of at
most $N$ positive normal products of at most three factors, each term
undergoes at most $N+2$ roundings. The engine widens the sum in the
required direction by a relative $(N+8)U$, since
\[
 (1-u)^{-(N+2)}-1\le\frac{(N+2)u}{1-(N+2)u}<(N+8)U
 \qquad(N<2^{40}).
\]
\emph{Merges.} Let $m$ be the number of pairs of an incoming cell
and a group state assigned to one new cell. Each pair contributes
a product of two factors per entry. At the last merge the engine
groups the effective weights into $e\le1008$ sums rounded up.
Each collision entry then receives at most $e$ products per pair,
each with a weight sum as third factor. Setting $e=0$ at earlier
merges, the engine takes $N=m+e$ for slices and $N=(m+e)(1+e)$
for collisions. There are at most $32768$ incoming cells and at
most $9889$ states in any group, so $m<2^{29}$ and $N<2^{40}$.

Let $M_G$ be the product of the primes in group $G$. The
\texttt{GROUPS} array in \texttt{engine/src/l4s.rs} and the
\texttt{b\_eff} entries in \texttt{run.json} give
\[
 \prod_G(M_G n_G^2)<2^{426},\qquad \min_g B_g^{\rm eff}>2^{-26}.
\]
A positive state probability is at least $1/M_G$, and a positive
slice or collision fraction is at least $1/n_G^2$. Thus every
positive product of these factors, even with a weight, exceeds
$2^{-452}$ in exact arithmetic. Allowing a factor of two loss per
group still gives $2^{-462}$ after ten groups, well above $2^{-1022}$.
This allowance suffices inductively. Each local factor takes fewer
than ten directed steps, and both the relative summation error and
the widening at each merge are below $0.001$.

\emph{Zeros.} Write $\eta=2^{-1074}$. By monotonicity, replacing
upper estimates for exact zeros by zero can only decrease the sum.
On the lower side, stepping down from zero gives $-\eta$ and the
subsequent multiplication by a probability and downward step can
give $-2\eta$. After $i$ merges an exact zero slice has a lower
estimate of magnitude at most $2^{32i}\eta$. Indeed, each incoming
product for such a slice has a zero factor before rounding. The
other lower factor has magnitude at most one. With $m<2^{29}$,
the factor $2^{32}$ per merge covers summation, product rounding
and the final downward step, even allowing $\eta$ absolute error
per nearest subnormal rounding. Two negative factors therefore
multiply to rounded zero. Products with just one negative factor
can only decrease a sum. Their combined magnitude is below
$2^{-700}$ through all nine merges, so they cannot cancel a
genuinely positive contribution. We may thus apply the relative
estimate to the positive terms alone.
In \texttt{final.bin} all $13{,}471$ negative lower entries equal
$-\eta$, and $1{,}258{,}464$ upper collision entries are subnormal.

\emph{Final evaluation.} The cluster bin moments use directed
products and sums. For each atom (cell, last state, cluster bin)
the engine widens the $90$-term collision sum as above. It uses
$1-4U$ on the linear term before and after multiplication by the bin
moment, and $1+6U$ on the collision term and again after adding the
tail. For each tested $j$, with products $t_1,t_2$ in
\eqref{eq:lower}, it takes
\[
 \max\{0,t_1-t_2-4U(t_1+t_2)\}.
\]
The correction covers both products and the two subtractions.
Zero is valid since the expressions tend to zero as $j\to\infty$.
Fewer than $2^8$ products and quotients
per atom need an absolute allowance, including two products per
collision entry. Subsequent amplification is below $2^{20}$ since
$P_{\rm lin}/\log2<7$, $8C_0P_{\rm quad}/(\log2)^2<300$ and the
state and bin factors are at most $2$. The engine deducts $2^{-1000}$
per atom after widening the cell sum, covering $2^8\,2^{20}\eta$,
and rounds down through the final reduction.

Separately, \texttt{check\_l4s.py} uses $u=2^{-53}$, $4u$ for the
difference, $(N+2)u$ for a sum of $N$ atoms, the same absolute
allowance and a downward \texttt{nextafter} after \texttt{fsum}.

\clearpage
\renewcommand{\bibliofont}{\fontsize{9}{10}\selectfont}
\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}